%% file: main.tex
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[hmargin=27mm,vmargin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The asymptotic order of the prime plateau in mixed van der Waerden numbers},pdfauthor={Danil Pokulevskii and Igor Silva}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\F}{\mathbb F}
\title{The asymptotic order of the prime plateau in mixed van der Waerden numbers}
\author{%
\begin{tabular}{@{}p{0.46\textwidth}@{\hspace{0.04\textwidth}}p{0.46\textwidth}@{}}
\centering Danil Pokulevskii & \centering Igor Silva \tabularnewline[4pt]
\centering\small ORCID: \href{https://orcid.org/0009-0005-9873-1294}{0009-0005-9873-1294} &
\centering\small ORCID: \href{https://orcid.org/0009-0000-0660-5236}{0009-0000-0660-5236} \tabularnewline[4pt]
\centering\small Novosibirsk State Technical University & \tabularnewline[-1pt]
\centering\small Novosibirsk, Russia & \tabularnewline
\end{tabular}%
}
\date{December 13, 2026}
\begin{document}
\maketitle
\begin{abstract}
Let $r_p(n)$ be the largest size of a subset of $\{1,\ldots,n\}$ containing no $p$-term arithmetic progression, where $p$ is an odd prime. At $n=p(p-1)$ one has $r_p(n)=(p-1)^2$. We study the first offset $D(p)$ at which this value increases. The main result is the unconditional order bound $D(p)=\Theta(p/\log p)$ as $p$ tends to infinity through the primes. The upper bound is obtained by grouping prime factors of the possible common differences and placing the resulting divisibility labels in distinct columns by a finite-field incidence argument. The lower bound uses congruence-preserving polynomial interpolation, a finite-field value-set estimate, and a continuation argument controlled by the surplus of a transversal. Equivalently, the classical lower bound for $w_2(p;r)$ is attained at exactly $D(p)-1$ consecutive integers $r$ starting at $p$. The existence and value of a leading asymptotic constant remain open.
\end{abstract}
\noindent\textbf{Keywords:} mixed van der Waerden numbers, arithmetic progressions, transversals, finite fields, congruence-preserving polynomials, divisibility covers.\\
\textbf{MSC 2020:} 05D10, 11B25, 11T06.

\input{sections/introduction}
\input{sections/preliminaries}
\input{sections/upper-bound}
\input{sections/lower-bound}
\input{sections/explicit-bounds}
\input{sections/formalization}
\input{sections/open-problems}
\section*{Research provenance and availability}
The research developed through the public discussion \cite{upstream} and the successive research notes \cite{log5,log7,log9,log11}. The original adaptive upper construction was posted at 22:26 UTC on 29 November 2026, the matching unrestricted lower argument at 23:01 UTC, and the two-sided result communicated to Silva at 23:03 UTC \cite{announcement}. Silva reported the end-to-end Lean theorem at 00:12 UTC on 30 November \cite{verified}. These dates document the development within this collaboration; they do not establish priority over all other literature. No claim of exhaustive priority checking or independent expert review is made.

Danil Pokulevskii proved the matching upper and lower bounds and prepared the manuscript. Igor Silva developed the initial structural lemmas and formalized the main result in Lean. The authors used AI extensively in developing the proofs, ChatGPT (GPT-6.2) for drafting, and Codex for verification and revision.

The \href{https://github.com/555tery/quandle-orbit-series/tree/prime-plateau-paper/ams-revisions/prime-plateau}{manuscript sources} are publicly available. This paper is licensed under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.

\clearpage
\bibliographystyle{amsplain}
\bibliography{references}
\end{document}

%% file: sections/introduction.tex
\section{Introduction and main result}
Mixed van der Waerden numbers ask for the first interval on which every coloring forces either a long monochromatic progression in a distinguished color or a repeated occurrence of some other color. In the case where all other forbidden progressions have length two, the corresponding extremal question is equivalent to studying subsets without a long arithmetic progression. Landman, Robertson and Culver \cite{LRC} introduced the notation $w_2(k;r)$ and obtained formulas in the range $k>r$. Khodkar and Landman \cite[Section~5, Question~4]{KL} subsequently asked for the values in the complementary range $k<r$ and gave an upper bound for $k<r<3(k-1)/2$. Maran, Reddy, Sharma and Tripathi \cite[Theorem~2.1]{Maran} established the lower bound $w_2(p;r)\geq(p-1)^2+r$ for primes $p$ and $r\geq p$, with equality at $r=p,p+1$ (Corollary~2.6). Their Remark~2.4 already records rigidity of minimum transversal configurations at the basic rectangle. Their Theorem~2.11 gives $p(p-1)+3\leq w_2(p;p+2)\leq p(p-1)+5$ for odd primes. They conjectured equality in the lower bound at $r=p+2$ for $p>3$ \cite[Conjecture~4.2]{Maran}; the first author's and second author's public research discussion includes a proof of this fixed-offset case, with a separate manuscript by Silva \cite{SilvaFixed}. The later paper of Sim, Tan and Wong \cite{STW} focuses on the complementary range $2\leq r\leq k$. Computational studies of mixed numbers, including Ahmed \cite{Ahmed2013} and Zhang's more recent certificate-based computations \cite{Zhang}, also treat families with multiple nontrivial progression lengths. These are distinct from the present asymptotic problem with one distinguished long color. Our question is different: we ask how long the initial consecutive equality range is as the prime $p$ grows.

For a prime $p\geq3$, put $w=p(p-1)$ and $b=(p-1)^2$, and write
\[
 D(p)=\min\{j\geq1:r_p(w+j)>b\}.
\]
As shown in Section~\ref{sec:prelim}, $r_p(w)=b$. Thus $D(p)$ is the first positive offset of increase of the extremal size. Proposition~\ref{prop:plateau} identifies the number of consecutive mixed-number equalities starting at $r=p$ as exactly $D(p)-1$.

\begin{theorem}\label{thm:main}
There are absolute constants $c,C>0$ such that, for every sufficiently large prime $p$,
\[
 c\frac{p}{\log p}\leq D(p)\leq C\frac{p}{\log p}.
\]
\end{theorem}

\begin{corollary}[Mixed van der Waerden numbers]\label{cor:mixed}
There exist absolute constants $c_1,C_1>0$ such that, for every sufficiently large prime $p$ and every integer $s\geq0$,
\[
\begin{aligned}
 w_2(p;p+s)&=(p-1)^2+p+s
 &&\text{if }s\leq c_1p/\log p,\\
 w_2(p;p+s)&>(p-1)^2+p+s
 &&\text{if }s\geq C_1p/\log p.
\end{aligned}
\]
In particular, Conjecture~4.2 of Maran et al.\ \cite{Maran} holds for all sufficiently large primes.
\end{corollary}
\begin{proof}
Proposition~\ref{prop:plateau} shows that equality holds precisely when $s+1<D(p)$. Take $c_1=c/2$ and $C_1=C$, where $c,C$ are the constants of Theorem~\ref{thm:main}. For large $p$ we have $c_1p/\log p+1<cp/\log p$, giving the first assertion. In the second range $s+1>D(p)$, so equality fails; the classical lower bound gives strict inequality. Finally $s=2$ belongs to the first range for sufficiently large $p$, and $(p-1)^2+p+2=p(p-1)+3$.
\end{proof}
This consequence does not replace the separate all-primes proof of the fixed-offset conjecture in \cite{SilvaFixed}.

The upper bound is constructive. Starting with the multiples of $p$ as a transversal, we restore the last multiple and replace it by holes assigned to the possible common differences. The main counting step is to compress these differences into $O(p/\log p)$ divisibility labels. The lower bound must apply to arbitrary transversals, not only to this particular construction. It follows by controlling both affine and nonaffine sequences of singleton rows in the grid of width $p$.

The row and matching framework was developed in the public research discussion \cite{upstream,SilvaInitial}; the one-restoration construction and finite-field matching were present in Silva's earlier sublinear-offset argument \cite{SilvaSublinear}, which gave $D(p)=O(p/\log\log p)$. Adaptive grouping improves that order to $O(p/\log p)$, as documented in \cite{log9,upperannouncement}. The finite congruence-preserving interpolation and diagonal-window estimates were developed in \cite{log5,log7}. The adaptive grouping argument \cite{log9} yielded the unrestricted upper bound, while the subsequent polynomial-continuation argument \cite{log11} established the unrestricted lower bound. Both were posted on 29 November 2026. Silva subsequently formalized the finite transfer \cite{SilvaTransfer}, the unrestricted lower estimate \cite{SilvaLower}, and the full two-sided theorem \cite{verified}. The fixed-length extremal problem of Erd\H{o}s \cite{Erdos142} asks for the asymptotics of $r_k(N)$ as $N$ tends to infinity for fixed $k$. Our regime instead has both $k=p$ and $N=p(p-1)+j$ varying, so the present result does not resolve that problem. It gives a partial answer in a growing range to the question of Khodkar and Landman. The new contribution is a two-sided estimate for the growing equality range, not the classical lower bound, the fixed-offset cases, or the individual classical interpolation and incidence tools. In related work, Ford \cite{Ford} studies counts of integers possessing divisors in prescribed intervals; our upper bound instead requires a simultaneous divisibility cover with bounded stretch. Bhunia \cite{Bhunia} studies good slopes of congruence-preserving permutations over residue rings, not continuation of a finite transversal trace. The comparisons are methodological rather than applications of those results. Theorem~\ref{thm:main} is an order estimate; it neither asserts a limiting constant nor resolves the general problem of determining mixed van der Waerden numbers.

%% file: sections/preliminaries.tex
\section{Preliminaries}\label{sec:prelim}
Write $[n]=\{1,\ldots,n\}$. For integers $p\geq3$ and $n\geq1$, let $r_p(n)$ be the maximum cardinality of a subset of $[n]$ containing no $p$-term arithmetic progression with positive common difference. Throughout the paper $p$ is an odd prime and all logarithms are natural. For $p=2$, $r_2(n)=1$ for every $n\geq1$ and there is no finite first increase; this is why we exclude that case. We use $w=p(p-1)$ and $b=(p-1)^2$. Write $\pi(x)$ for the number of primes at most $x$ and $\theta(x)=\sum_{\ell\leq x,\ \ell\ {\rm prime}}\log\ell$. We use the prime number theorem in the forms $\theta(x)\sim x$, $\pi(x)\sim x/\log x$ and $\log\operatorname{lcm}(1,\ldots,\lfloor x\rfloor)\sim x$. The last form follows from $\log\operatorname{lcm}(1,\ldots,\lfloor x\rfloor)=\sum_{\ell^a\leq x}\log\ell$, whose prime-power terms with $a\geq2$ are $O(\sqrt{x}\log^2 x)$. The notation $A\ll B$ means $A=O(B)$.

\begin{lemma}\label{lem:baseline}
One has $r_p(w)=b$, and $D(p)$ is finite.
\end{lemma}
\begin{proof}
The $p-1$ disjoint consecutive intervals of length $p$ in $[w]$ must each omit at least one point, giving $r_p(w)\leq b$. Conversely, delete all multiples of $p$ from $[w]$. A $p$-term progression in this interval has common difference at most $p-1$; by primality its terms represent every residue modulo $p$. Hence it meets a deleted point. The remaining set has size $b$. Finally, the powers of two contain no three-term arithmetic progression and give arbitrarily large progression-free sets as the interval grows.
\end{proof}

A transversal is a set meeting every $p$-term progression in the ambient interval. Taking complements gives
\begin{equation}\label{eq:affordable}
 r_p(w+j)>b\quad\Longleftrightarrow\quad
 \exists H\subseteq[w+j]\text{ transversal},\quad |H|\leq p+j-2.
\end{equation}
We call a transversal satisfying this inequality affordable.

For $1\leq j<p$, arrange $[w+j]$ in $p-1$ full rows of length $p$, followed by a partial row of length $j$. A point $ip+c$ has column $c$ for $1\leq c\leq p$. Every full row meets an affordable transversal (a singleton row contains exactly one point of the transversal, called a hole). The first $j$ columns also meet it, since each is itself a $p$-term progression of common difference $p$. A window of $d$ consecutive full rows contains $d$ disjoint progressions of common difference $d$, one in each residue class modulo $d$. Consequently the holes of any such window meet every residue class modulo $d$.

\begin{figure}[htbp]
\centering
\setlength{\tabcolsep}{3pt}
\renewcommand{\arraystretch}{1.05}
\begin{tabular}{ccc}
\textnormal{(a) Grid and tail}&\textnormal{(b) Affine run}&\textnormal{(c) Prefix matching}\\[3pt]
$\begin{array}{|ccccc|}\hline
 \cdot&\cdot&\bullet&\cdot&\cdot\\
 \cdot&\bullet&\cdot&\cdot&\bullet\\
 \cdot&\cdot&\bullet&\cdot&\cdot\\
 \cdot&\bullet&\cdot&\cdot&\cdot\\ \hline
 \cdot&\bullet&&&\\ \cline{1-2}
\end{array}$&
$\begin{array}{|ccccccc|}\hline
 \cdot&\cdot&\cdot&\cdot&\cdot&\cdot&\bullet\\
 \cdot&\cdot&\cdot&\cdot&\bullet&\cdot&\cdot\\
 \cdot&\cdot&\bullet&\cdot&\cdot&\cdot&\cdot\\
 \bullet&\cdot&\cdot&\cdot&\cdot&\cdot&\cdot\\ \hline
\end{array}$&
$\begin{array}{|ccccc|l}\cline{1-5}
 \cdot&\cdot&\bullet&\cdot&\cdot&f(0)\\
 \cdot&\cdot&\bullet&\cdot&\cdot&f(1)\\
 \cdot&\circ&\bullet&\cdot&\cdot&f(3),f(2)\\
 \cdot&\cdot&\times&\cdot&\cdot&\\ \cline{1-5}
\end{array}$
\end{tabular}
\caption{Local illustrations. Dots denote retained sites and the other marks denote holes. (a) Full rows and the partial row. (b) An affine run for $p=7$, $q=2$ with spacing $5$. (c) The prefix invariant of Lemma~\ref{lem:nonaffine} for $p=5$. The values of $f(t)=3+5t-6\binom{t}{3}$ at $0,1,2,3$ are $3,8,13,12$. The open circle $f(3)$ lies in the third row. The cross at $18$ is still unused. Panels (b) and (c) illustrate local conditions only, without imposing the hypotheses on the length or surplus of a long run.}
\label{fig:grid}
\end{figure}

For a full row $i$, let $E_i$ be the number of holes minus one, and let $E_{\rm tail}$ be the number of holes in the partial row. Then
\begin{equation}\label{eq:surplus}
 \sum_i E_i+E_{\rm tail}\leq j-1.
\end{equation}
In particular there are at most $j-1$ nonsingleton full rows and at most $j$ maximal runs of singleton full rows.

For the mixed number $w_2(p;r)$, where there are $r$ colors and a pair of sites in any nondistinguished color is forbidden, an avoiding coloring of $[n]$ exists precisely when $n-r_p(n)\leq r-1$. Indeed the distinguished color must be progression-free and every other color occurs at most once; conversely a largest progression-free set can be assigned the distinguished color and its complement distinct other colors. Thus
\[
 w_2(p;r)=\min\{n\geq1:n-r_p(n)\geq r\}.
\]
Put $T(n)=n-r_p(n)$ and $T(0)=0$. Both $r_p(n)$ and $T(n)$ are nondecreasing with successive increments zero or one, by restriction to the preceding interval and by adding at most one point. In particular $T(w)=p-1$.

\begin{proposition}[Exact mixed-number interpretation]\label{prop:plateau}
For every prime $p\geq3$ and every integer $r\geq p$,
\[
 w_2(p;r)\geq (p-1)^2+r,
\]
with equality if and only if $r\leq p+D(p)-2$. Thus the number of consecutive values of $r\geq p$ attaining the lower bound is $D(p)-1$.
\end{proposition}
\begin{proof}
Set $n=b+r=w+(r-p+1)$. Since $n-1\geq w$ and $r_p(n-1)\geq b$, one has $T(n-1)\leq r-1$, giving the lower bound. At $n$ we have $T(n)\geq r$ exactly when $r_p(n)=b$, since $r_p(n)\geq b$. By monotonicity and the definition of $D(p)$, this is equivalent to $r-p+1<D(p)$, proving the assertion.
\end{proof}
Theorem~\ref{thm:main} therefore determines the order of the length of the initial equality range of the classical lower bound in \cite[Theorem~2.1]{Maran}, as the prime $p$ grows.

%% file: sections/upper-bound.tex
\section{The upper bound}\label{sec:upper}
We establish the upper half of Theorem~\ref{thm:main} using the adaptive grouping construction of \cite{log9}, based on the one-restoration and matching framework of \cite{SilvaSublinear}. All implicit constants in this section are absolute once the parameter $\delta=1/20$ is fixed.

\begin{lemma}[Adaptive divisibility labels]\label{lem:labels}
Fix $\delta>0$. For every sufficiently large prime $p$ there is a finite set $S$ of positive integers, all coprime to $p$, and a map $g:[p-1]\to S$ such that
\[
 |S|\ll_\delta p/\log p,\qquad d\mid g(d),\qquad
 g(d)/d\leq p^{2\delta}.
\]
In particular every used label is at most $p^{1+2\delta}$.
\end{lemma}
\begin{proof}
Put $L=\log p$ and $y=c_\delta L$ with $c_\delta>0$ sufficiently small. Set
\[
 Q=\prod_{\substack{\ell\leq y\\\ell\ {\rm prime}}}
 \ell^{\lceil2\log y/\log\ell\rceil}.
\]
The usual Chebyshev estimates for $\pi(y)$ and $\theta(y)$ give $\log Q=O(y)$, so we can arrange $Q\leq p^\delta$. The number of integers $d<p$ whose exponent at a prime $\ell\leq y$ exceeds that in $Q$ is at most
\[
 p\sum_{\ell\leq y,\ \ell\ {\rm prime}}
 \ell^{-1-\lceil2\log y/\log\ell\rceil}
 \leq p\pi(y)/y^2=o(p/L).
\]
Give each of these exceptional integers its own label $d$.

For the other integers write $d=tu$, where $t\mid Q$ and every prime factor of $u$ exceeds $y$. If $u=1$, assign $d$ the label $Q$. Otherwise let $k=\Omega(u)$, the number of prime factors counted with multiplicity. In each dyadic interval $[2^h,2^{h+1})$ partition the primes strictly between $y$ and $p$ into successive full groups of size
\[
 K_{k,h}=\max\{1,\lfloor\delta L/(k(h+1)\log 2)\rfloor\}
\]
members, allowing one final group of smaller size in each bin. For each group let $B$ be the product of its primes and $r$ its smallest prime. Replace each prime factor of $u$ by the product of its group, with repetitions retained, and take $g(d)$ to be $Q$ times all these products. This label is divisible by $d$ and prime to $p$. For each replacement $\ell\mapsto B$, the inequality
\[
 \log(B/\ell)\leq (K_{k,h}-1)(h+1)\log 2
 \leq \delta L/k
\]
holds (if $K_{k,h}=1$, the left side is zero). Hence $g(d)/d\leq p^{2\delta}$.

It remains to count labels, rather than the original integers. Let $P_k$ be the set of group representatives. Chebyshev's bound in each dyadic interval, together with the rounding of the number of groups, gives
\[
 |P_k\cap[2^h,2^{h+1})|
 \ll_\delta 2^h\min\{1/(h+1),k/L\}.
\]
Indeed the reciprocal group size is bounded by the minimum of $1$ and $2k(h+1)\log 2/(\delta L)$, and the final incomplete group contributes at most one. For a nonempty bin, $2^h>y/2$ and $h+1=O(L)$, so this extra unit is absorbed in the displayed bound. Summing geometrically, and then summing reciprocal weights over bins, respectively gives
\begin{equation}\label{eq:representatives}
 \#\{r\in P_k:r\leq X\}\ll_\delta kX/L,\qquad
 \sum_{r\in P_k}\frac1r\ll_\delta 1+\log(k+1).
\end{equation}
For the second inequality, split the dyadic indices at a constant multiple of $L/k$; the initial part contributes $O_\delta(1)$ and the remaining harmonic sum is $O_\delta(1+\log(k+1))$.

The representatives of an assigned multiset have product at most $u<p$. Remove one largest representative and denote the product of the other $k-1$ by $v$. By \eqref{eq:representatives} there are at most $O_\delta(kp/(Lv))$ possible last representatives. The sum of $1/v$ over all multisets of size $k-1$ is
\[
 [z^{k-1}]\prod_{r\in P_k}(1-z/r)^{-1}
 \leq 2^{-(k-1)}\prod_{r\in P_k}(1-2/r)^{-1}.
\]
For large $p$ all representatives exceed $4$. Using $-\log(1-2/r)\leq4/r$ and \eqref{eq:representatives}, the last product is $O_\delta((k+1)^{A_\delta})$ for some constant $A_\delta$. The number of possible labels with this $k$ is therefore bounded by
\[
 O_\delta\!\left(\frac{p}{L}\,k(k+1)^{A_\delta}2^{-k}\right).
\]
The sum over $k\geq1$ converges after division by $p/L$. Adding the exceptional labels and the possible label $Q$ proves the assertion. Identical labels can be identified, and unused labels discarded.
\end{proof}

\begin{corollary}[Bounded-stretch divisibility covers]\label{cor:cover}
For a fixed real $\varepsilon>0$ and integer $N\geq2$, let $M_\varepsilon(N)$ be the minimum cardinality of a finite set $S\subseteq\mathbb Z_{>0}$ such that for every $d\in[N]$ there is $s\in S$ with $d\mid s$ and $s/d\leq N^\varepsilon$. Then
\[
 M_\varepsilon(N)=\Theta_\varepsilon(N/\log N).
\]
Moreover, if $0<\varepsilon<1$, then
\[
 \liminf_{N\to\infty}\frac{M_\varepsilon(N)\log N}{N}\geq1.
\]
\end{corollary}
\begin{proof}
Choose a prime $P$ with $N<P<2N$ by Bertrand's postulate. Apply Lemma~\ref{lem:labels} with $\delta=\varepsilon/4$ and restrict the assignment to $[N]$. The number of labels is $O_\varepsilon(N/\log N)$ and the stretch is at most $P^{\varepsilon/2}\leq N^\varepsilon$ for $N\geq2$.

For the converse, discard unused labels; each remaining label is at most $N^{1+\varepsilon}$. Any such label is divisible by at most $O_\varepsilon(1)$ distinct primes in $(N/2,N]$, since their product divides the label. The prime number theorem therefore gives the lower bound of order $N/\log N$. When $\varepsilon<1$, two distinct primes greater than $N^{(1+\varepsilon)/2}$ cannot divide the same label. The number of primes in $(N^{(1+\varepsilon)/2},N]$ is $(1-o(1))N/\log N$, giving the sharper assertion.
\end{proof}
This consequence is independent of arithmetic-progression transversals. It concerns a simultaneous cover of all integers in an initial interval, rather than a count of integers possessing divisors in a prescribed range.

\begin{lemma}[Finite-field incidence obstruction]\label{lem:incidence}
Let $X,Y,Z\subseteq\F_p$. Suppose no $x\in X$, $y\in Y$ and $u,v\in Z$ satisfy $xy=u+v$. Then
\[
 |X||Y||Z|^2\leq p^3.
\]
\end{lemma}
\begin{proof}
This is the zero-incidence case of the finite-field point-line estimate of Vinh \cite{Vinh}; we give the elementary second-moment proof. The points $Y\times Z$ have no incidence with the distinct lines $t=xs-v$ indexed by $(x,v)\in X\times Z$. If there are $M=|X||Z|$ such lines and $f$ denotes the number passing through a point, then
\[
 \sum f=pM,\qquad \sum f^2\leq pM+M^2.
\]
The second inequality follows by counting ordered pairs of distinct lines, each intersecting in at most one point. Thus $\sum(f-M/p)^2\leq pM$ on $\F_p^2$. The points in $Y\times Z$ have $f=0$, so $|Y||Z|(M/p)^2\leq pM$. The result follows, with the case $M=0$ immediate.
\end{proof}

\begin{theorem}\label{thm:upper}
For every sufficiently large prime $p$, $D(p)\ll p/\log p$.
\end{theorem}
\begin{proof}
Apply Lemma~\ref{lem:labels} with $\delta=1/20$. Take $j=\lceil Cp/\log p\rceil$, with $C$ sufficiently large that $|S|\leq j/8$, and $h=\lfloor p^{1-2\delta}/8\rfloor$. For large $p$ we have $3\leq j<p/2$. We first match labels to columns in $\{3,\ldots,j\}$: join a label $s$ to column $c$ if $c\equiv-as\pmod p$ for some $1\leq a\leq2h$.

Choose a maximal matching, with unmatched labels $S_0$ and unmatched columns $B_0$. Then $|B_0|\geq j-2-|S|\geq j/2$. In Lemma~\ref{lem:incidence} take
\[
 X=\{-s^{-1}\bmod p:s\in S_0\},\quad
 Y=B_0,\quad Z=[h].
\]
An equation $xy=u+v$ would give an edge between two unmatched vertices, so it is impossible. Labels need not be distinct modulo $p$; however, each residue has at most $1+\lfloor p^{2\delta}\rfloor$ representatives among the labels. Hence
\[
 |S_0|\leq (1+\lfloor p^{2\delta}\rfloor)
 \frac{p^3}{|B_0|h^2}=O(p^{6\delta}\log p).
\]
For each unmatched label $s$, the distinct differences $d$ assigned to it give distinct positive integer quotients $s/d\leq p^{2\delta}$. Consequently the total number of unmatched differences is
\[
 O(p^{8\delta}\log p)=o(p/\log p).
\]
This quotient count, suggested in the finite transfer developed by Silva \cite{SilvaTransfer}, avoids the need for a divisor-function bound.

We now construct the transversal in $[w+j]$. Retain as holes the $p-2$ old points $p,2p,\ldots,(p-2)p$, restoring $w$ to the progression-free set. Reserve columns $1$ and $2$ for the holes $w+1$ and $w-(p-2)$, respectively. For every matched label $s$ with multiplier $a$, place a hole at $w-as$ in the matched column. For each difference $d\geq2$ assigned to that label,
\[
 as/d\leq 2h p^{2\delta}\leq p/4.
\]
The same stretch bound holds for every difference assigned to $s$, including $d=1$ if necessary, so $as\leq (p/4)(p-1)<w$. Thus this hole is positive and, for $d\geq2$, can be reached from $w$ in at most $p/4$ backward steps of size $d$.

For each difference $2\leq d<p$ whose label was left unmatched, choose a fresh column $c\in\{3,\ldots,j\}$ and an integer $t$ satisfying
\[
 c\equiv-td\pmod p,\qquad 1\leq t\leq p-1-\lfloor j/d\rfloor.
\]
Such a column exists: multiplication by $-d$ permutes the nonzero residues, and at most $\lfloor j/d\rfloor\leq j/2$ columns are forbidden by the upper bound on $t$. More than $j/2$ columns remain free at every step because at most $j/8$ labels were matched and there are $o(j)$ unmatched differences. Place the hole $w-td>0$. Finally put a hole at $w+c$ in each unused column $c\leq j$.

There is exactly one new hole in each of columns $1,\ldots,j$. Every $p$-term progression in $[w+j]$ has common difference $d\leq p$. If $d=p$, it lies in one of those columns and meets a hole. If $d<p$, its terms meet each residue class modulo $p$ exactly once, so it either hits an old multiple of $p$ or passes through $w$. For $d=1$, a progression through $w$ which extends rightward contains $w+1$; otherwise it ends at $w$ and contains $w-(p-2)$. For $2\leq d<p$, a progression through $w$ has at least $p-1-\lfloor j/d\rfloor$ terms to its left. It therefore contains its assigned hole, whether matched or placed in the subsequent repair.

The transversal has exactly $p-2+j$ holes. By \eqref{eq:affordable}, $D(p)\leq j$, completing the proof.
\end{proof}

\begin{remark}[Restricted one-restoration order]\label{rem:one}
Let $D_1(p)$ be the least positive offset admitting an affordable transversal which contains exactly $p-2$ of the $p-1$ multiples of $p$ in $[w]$. The construction above proves $D_1(p)=O(p/\log p)$ and $D(p)\leq D_1(p)$. For completeness, the lower estimate for this restricted class in \cite{log9} has a short independent proof.

Let $x$ be the missing multiple and $U$ the holes outside these $p-1$ multiples. For an affordable offset $j<p$, we have $|U|\leq j$. For every prime $\ell<p$, the residue line through $x$ modulo $\ell$ contains at least $p$ sites in $[w+j]$, since $w\geq p\ell$. It therefore contains a $p$-term progression of step $\ell$ through $x$. This progression contains no other multiple of $p$ and must meet $U$. Hence $\prod_{\ell<p,\ \ell\ {\rm prime}}\ell$ divides $\prod_{y\in U}|y-x|$, whose nonzero factors are less than $p^2$. The prime number theorem gives
\[
 (1-o(1))p\leq 2|U|\log p\leq2j\log p.
\]
The case $j\geq p$ is automatic for this lower estimate. Thus $D_1(p)\geq(1/2-o(1))p/\log p$, and $D_1(p)=\Theta(p/\log p)$. This restricted argument does not imply the lower bound on $D(p)$; the latter requires Section~\ref{sec:lower}.
\end{remark}

%% file: sections/lower-bound.tex
\section{The lower bound}\label{sec:lower}
We now consider an arbitrary affordable transversal. The argument follows \cite{log11}, using the earlier finite interpolation and diagonal-window estimates of \cite{log5,log7}. It is enough to consider $1\leq j\leq p/4$, since larger offsets already exceed any fixed constant multiple of $p/\log p$ for sufficiently large $p$. We use the notation and surplus budget of Section~\ref{sec:prelim}. For any row interval $I$, let $E(I)$ denote the sum of its surpluses, including the partial row if present. All statements below are for sufficiently large primes.

\subsection{Singleton runs and interpolation}
A polynomial $f\in\mathbb Q[T]$ is called integer-valued and congruence-preserving on $\mathbb Z_{\geq0}$ if $f(a)\in\mathbb Z$ for every nonnegative integer $a$ and $a-b\mid f(a)-f(b)$ whenever $a>b\geq0$. Equivalently, it induces a well-defined map modulo every positive integer. Here and below the equivalence concerns integer-valued polynomials.
Let $h_0,\ldots,h_{L-1}$ be the physical positions of the unique holes in a run of $L$ consecutive full rows, listed in row order. Every window of $d$ rows inside the run contains one hole in each residue class modulo $d$. Comparing consecutive such windows yields
\begin{equation}\label{eq:congruence}
 d\mid h_{i+d}-h_i\qquad (0\leq i<i+d<L).
\end{equation}
Moreover, consecutive singleton columns are nonincreasing: otherwise the gap between consecutive holes would exceed $p$ and contain a $p$-term progression of common difference one.

Let
\[
 f(T)=\sum_{r=0}^{L-1}a_r\binom{T}{r},
 \qquad a_r=\Delta^r h_0
\]
be the Newton interpolant of this trace. Here $\Delta$ is the forward difference operator.

\begin{lemma}\label{lem:newton}
The polynomial $f$ is integer-valued and congruence-preserving on nonnegative integers. Its degree $m$ satisfies $m\leq32\log p$. For every prime $\ell\leq L$ its induced map modulo $\ell$ is a permutation.
\end{lemma}
\begin{proof}
The divisibility criterion for congruence-preserving Newton polynomials is classical (see \cite{Hall,CGG,CGGfinite,CGGNewton}); the following finite-trace argument includes its proof. The degree estimate is related to the classical Hall--Ruzsa polynomiality theorem for globally congruence-preserving functions with controlled growth (see \cite{ODesky}). Here we start with a finite trace and must prove that its continuation consists of actual holes; that conclusion does not follow from global polynomiality alone. Put $M_r=\operatorname{lcm}(1,\ldots,r)$ for $r\geq1$ and $M_0=1$. The function $M_r\binom{T}{r}$ preserves congruences: for a positive increment $d$, Vandermonde's identity expresses its difference as a sum of terms involving $M_r\binom{d}{s}$, and $d\mid M_r\binom{d}{s}$ follows from $s\binom{d}{s}=d\binom{d-1}{s-1}$ and $s\mid M_r$. Inductively subtract the Newton terms already determined. The residual is congruence-preserving on the original trace and vanishes at $0,\ldots,r-1$; its value $a_r$ at $r$ is therefore divisible by $1,\ldots,r$. This proves $M_r\mid a_r$ and hence global congruence preservation.

Since all original hole positions lie in $[1,w]$, the elementary difference bound gives $|a_r|\leq2^rw$. The prime number theorem implies $\log M_r\sim r$ as $r\to\infty$. For all sufficiently large $r$ with $a_r\neq0$, this gives
\[
 (0.9-\log2)r\leq \log w<2\log p.
\]
Together with the finitely many smaller indices this implies $m\leq32\log p$. Finally the first $\ell$ holes give all residue classes modulo $\ell$, and global congruence preservation defines the claimed permutation.
\end{proof}

The same lemma applies after reflecting the full rectangle by $x\mapsto w+1-x$, since reflection preserves all progressions lying in that rectangle. We shall also use an extrapolation bound. Whenever $k\geq m+1$ and $f(0),\ldots,f(k-1)\in[1,w]$, the identity $\Delta^{m+1}f=0$ yields, for every $y\in[1,w]$,
\begin{equation}\label{eq:extrapolation}
 |f(k)-y|\leq 2^{m+1}w\leq p^{32}.
\end{equation}
Indeed, $f(k)$ is a signed binomial combination of its previous $m+1$ values with sum of absolute coefficients $2^{m+1}-1$.

\subsection{A finite-field value-set gap}
\begin{lemma}\label{lem:gap}
Let $\ell$ be prime and $1\leq m<\ell$. If a polynomial $F\in\F_\ell[T]$ of degree at most $m$ is not a permutation of $\F_\ell$, then its image omits at least $\lceil(\ell-1)/m\rceil$ elements.
\end{lemma}
\begin{proof}
This is the prime-field case of a standard value-set estimate \cite{WSC}. For completeness, if $F$ is constant the assertion is immediate. Otherwise, for $1\leq t\leq\lfloor(\ell-2)/m\rfloor$ we have $\sum_x F(x)^t=\sum_x x^t=0$ in $\F_\ell$, by the sums of powers in a finite field. Cancel one occurrence of every present value from the multiset of polynomial values and the multiset of all field elements. The two remaining multisets, of repeated and missing values, have disjoint supports and the same cardinality $D>0$. If $D\leq\lfloor(\ell-2)/m\rfloor$, their first $D$ power sums agree. Newton's identities, with $1,\ldots,D$ invertible in $\F_\ell$, imply equality of their monic root polynomials and therefore of the multisets, a contradiction.
\end{proof}

\subsection{Continuation of a nonaffine trace}
Put $T_0=\lceil256\log p\rceil$. A maximal singleton run is called long if its length is at least $T_0$, and affine if its trace interpolant has degree one. (A run with at least two rows cannot have degree zero.)

\begin{lemma}\label{lem:nonaffine}
Every long nonaffine singleton run is contained in a row interval $I$ satisfying
\[
 |I|\leq129(E(I)+1)\log p.
\]
\end{lemma}
\begin{proof}
Orient the full rectangle, reflecting if necessary, so that from the beginning of the run there are $K\geq(p-1)/2$ full rows available. Reflecting reverses the trace and sends $f(T)$ to $w+1-f(L-1-T)$, preserving its degree. Number these rows $0,\ldots,K-1$, and write $E(k)$ for the surplus of the first $k$ rows. Here $L$ is the length of the initial run and $f$ is its Newton polynomial in the chosen orientation, of degree $2\leq m\leq32\log p$.

We maintain the following properties for a prefix of length $k\geq L$:
\begin{enumerate}
\item the values $f(0),\ldots,f(k-1)$ are distinct actual holes;
\item each $f(i)$ lies in one of the first $i+1$ rows;
\item the induced function of $f$ modulo each prime $\ell\leq k$ is a permutation.
\end{enumerate}
The initial run satisfies all three by Lemma~\ref{lem:newton}. Suppose $k<K$ and
\begin{equation}\label{eq:budget}
 E(k+1)+1\leq \frac{k}{128\log p}.
\end{equation}
Let $U$ be the holes in the first $k+1$ rows not yet used by the $k$ values of the prefix. Thus $|U|=E(k+1)+1$.

For each prime $\ell\leq k$, the last $\ell$ rows of this enlarged prefix meet every residue class modulo $\ell$. By property (2), a used value with index $i\leq k-\ell$ is outside that window. For the other used indices $k-\ell+1\leq i<k$, property (3) and congruence preservation imply $f(i)\not\equiv f(k)\pmod\ell$. Hence some $y\in U$ satisfies $y\equiv f(k)\pmod\ell$. If $f(k)\notin U$, the product $\prod_{y\in U}|f(k)-y|$ is nonzero and divisible by every prime at most $k$. By \eqref{eq:extrapolation} and \eqref{eq:budget},
\[
 \theta(k)\leq32|U|\log p\leq k/4.
\]
But $\theta(k)\geq k/2$ for all $k\geq T_0$ when $p$ is sufficiently large, by the prime number theorem. Thus $f(k)\in U$, proving properties (1) and (2) at the next step.

Only the modulus $\ell=k+1$ needs to be considered for property (3), and only when it is prime. The first $\ell$ rows cover every residue modulo $\ell$. There are exactly $E(\ell)$ holes other than the $\ell$ polynomial values, so the values omit at most $E(\ell)$ residues. Since $m<\ell$, the Newton polynomial reduces to an ordinary polynomial over $\F_\ell$ of degree at most $m$. Now $mE(\ell)\leq k/4<\ell-1$, and Lemma~\ref{lem:gap} forces it to be a permutation. This completes the extension.

If the induction reaches $K$ (including when $L=K$ initially), all $K$ polynomial values lie in $[1,w]$. For $h=\lfloor(K-1)/m\rfloor$ the $m$th difference of step $h$ at zero equals $a_mh^m$. Its absolute value is at most $2^mw$, so $(h/2)^m\leq w$. Since $h\gg p/\log p$, this is impossible for $m\geq3$ and large $p$. If $m=2$, every odd prime $\ell\leq K$ divides $a_2$, since a genuine quadratic over a field of odd characteristic cannot permute that field. Their product exceeds $4w$ for large $p$, contradicting $0<|a_2|\leq4w$.

Hence the continuation stops at some $k<K$ because \eqref{eq:budget} fails. The first $k+1$ rows form an interval containing the original run, and
\[
 k+1\leq129(E(k+1)+1)\log p
\]
for large $p$. Mapping the row interval back if reflected proves the lemma.
\end{proof}

\subsection{Affine traces and the surplus budget}
\begin{lemma}\label{lem:affine}
Every long affine singleton run is contained in a row interval $I$ satisfying
\[
 |I|\leq129(E(I)+1)\log p.
\]
\end{lemma}
\begin{proof}
This is the diagonal-window argument of \cite{log7}, extending the vertical frontier in \cite{SilvaInitial}; the exact window count was independently checked and formalized in \cite{SilvaDiagonal}. Let $L\geq T_0$ be its length. The holes are equally spaced by some $b'=p-q$, where $0\leq q<p$ and $q(L-1)\leq p-1$ by the nonincreasing column property. In particular $q=o(p)$ uniformly for long runs. Extend this progression of holes maximally in both directions within $[1,N]$, where $N=w+j$; write its first point as $a$ and its length as $B\geq L$.

If $q=0$, a whole column cannot consist of holes: a column outside the first $j$ has $p-1$ sites and requires an additional hole in each of the first $j$ columns, while a column among the first $j$ has $p$ sites and requires a hole in the other $j-1$ columns. Both cases exceed the affordable budget. Hence at least one adjacent point of the maximal chain is inside the ambient interval and is retained.

If $q>0$, the interval $[1,pb']\subseteq[1,w]$ has a $p$-term progression in every residue class modulo $b'$. Thus there must be holes in all $b'$ residue classes. The $B$ anchors in one class imply $B-1\leq |H|-b'\leq j+q-2$, so $B\leq p/4+o(p)$. At least one of the adjacent prospective points $a-b'$ and $a+Bb'$ satisfies
\[
 a-b'\geq qB+1\quad\text{or}\quad a+Bb'\leq N-qB,
\]
respectively. Otherwise $N<(B+1)b'+2qB$, impossible since the right side is at most $(1/4+o(1))p^2$. The qualifying point is inside the ambient interval and retained by maximality.

For this local argument, reflect the ambient interval if necessary (the original row partition will be used again after mapping back) and write the anchors as $x+b',\ldots,x+Bb'$ with $x$ retained. In either case the interval
\[
 J=[x-qB,x+b'B]
\]
lies inside the ambient interval. For every prime $d\leq B$ not dividing $b'$, the progression from $x-qd$ to $x+(b'-1)d$ of common difference $d$ has $q+b'=p$ terms. It lies in $J$ and avoids all anchors: a positive anchor distance $ib'$ divisible by $d$ would require $i\geq d$, and then $ib'\geq db'>(b'-1)d$. Thus it must meet a nonanchor hole at a nonzero distance from $x$ divisible by $d$. If $u$ is the number of nonanchor holes in $J$, the product of these primes divides the product of their nonzero distances (using all nonanchor holes once); the primes omitted because they divide $b'$ have product at most $b'$. Hence
\[
 \theta(B)\leq \log b'+2u\log p.
\]
Here all distances are less than $p^2$.

In the original coordinates $J$ spans a distance of $Bp$ and meets exactly $B+1$ rows, including a partial row if present. Let $I$ consist of these rows. There are at most $B+1+E(I)$ holes in them and $B$ anchors, so $u\leq1+E(I)$. Since $\theta(B)\geq B/2$ for large $p$, we get
\[
 |I|=B+1\leq7(E(I)+1)\log p.
\]
The interval contains the original run, which proves the desired inequality.
\end{proof}

\begin{theorem}\label{thm:lower}
For every sufficiently large prime $p$,
\[
 D(p)\geq \frac{p}{1100\log p}.
\]
\end{theorem}
\begin{proof}
Choose one interval from Lemmas~\ref{lem:nonaffine} and \ref{lem:affine} for every long run. Greedily select a disjoint subfamily, considering the intervals in nonincreasing order of length. Every discarded interval intersects a selected interval of at least its length, so is contained in the enlargement of that selected interval by its length on each side. Thus the number of rows in long runs is at most
\[
 3\sum_{I\ {\rm selected}}|I|
 \leq387\log p\sum_{I\ {\rm selected}}(E(I)+1)
 \leq774j\log p.
\]
The last step uses disjointness on original row indices and \eqref{eq:surplus}, as well as the bound of $j$ on the number of singleton runs. Short runs have total length at most $256j\log p$, since their integer lengths are less than $\lceil256\log p\rceil$. There are at most $j-1$ exceptional full rows. Summing the three bounds gives $p-1\leq1031j\log p$ for sufficiently large $p$, so every affordable offset satisfies $j\geq p/(1100\log p)$. The same conclusion holds when $j>p/4$. Apply this to $j=D(p)$.
\end{proof}

Theorems~\ref{thm:upper} and \ref{thm:lower} prove Theorem~\ref{thm:main}. The prime number theorem is used only in its ordinary form, without a prime-distribution hypothesis in arithmetic progressions.

%% file: sections/explicit-bounds.tex
\section{Small exact examples}\label{sec:examples}
For illustration, Table~\ref{tab:examples} gives the first increase for three small odd primes. These values were obtained by exhaustive finite search, not by extrapolation from Theorem~\ref{thm:main}. The last column lists an affordable transversal at the stated offset.

\begin{table}[htbp]
\centering
\begin{tabular}{rrrrl}
\hline
$p$ & $w$ & $D(p)$ & $w+D(p)$ & Holes\\
\hline
$3$ & $6$ & $3$ & $9$ & $3,4,5,7$\\
$5$ & $20$ & $4$ & $24$ & $3,4,6,11,16,17,21$\\
$7$ & $42$ & $4$ & $46$ & $7,14,21,28,30,32,35,38,43$\\
\hline
\end{tabular}
\caption{Exact first increases for small primes.}
\label{tab:examples}
\end{table}

The enumeration is an exact decision procedure for \eqref{eq:affordable}. Generate every progression $A=\{a,a+d,\ldots,a+(p-1)d\}\subseteq[N]$ with $d\geq1$. Starting from $H=\varnothing$, discard all progressions already meeting $H$. If none remain, return $H$; otherwise, if the budget $p+j-2$ is exhausted, reject this branch. Choose an uncovered progression $A$ and recursively test $H\cup\{x\}$ for every $x\in A$. Reject a branch early if a pairwise disjoint family of uncovered progressions is larger than the remaining budget. This pruning is valid because each member needs a distinct additional hole. The procedure is exhaustive, since any extension to a transversal must meet the chosen progression. For each of the listed primes all offsets below the reported value were rejected and the displayed witness was found at that value. By direct inspection (or the same enumeration) each witness meets every progression at its endpoint. The implementation and reproduction instructions are available alongside the \href{https://github.com/555tery/quandle-orbit-series/tree/prime-plateau-paper/papers/prime-plateau}{manuscript sources}. No computational input is used in the asymptotic proof.

%% file: sections/formalization.tex
\section{Formal verification and reproducibility}
The public formalization record \cite{verified} reports an end-to-end Lean theorem asserting $D(p)=\Theta(p/\log p)$ along the primes, including the arithmetic label count, finite incidence transfer and unrestricted lower estimate. The fully quantified bound is \nolinkurl{Erdos142Adaptive.two_sided_wait} and the asymptotic statement is \nolinkurl{Erdos142Adaptive.prime_wait_isTheta}, in \href{https://github.com/igor9silva/open-math-agents/blob/d3c3f1575f61fd8672ee5406b770d80e53fa118b/research/erdos142/prime-row-rigidity/lean/OrdemDaEsperaNosPrimos.lean}{\nolinkurl{OrdemDaEsperaNosPrimos.lean}}, at revision \nolinkurl{d3c3f1575f61fd8672ee5406b770d80e53fa118b}. The accompanying \href{https://github.com/igor9silva/open-math-agents/blob/d3c3f1575f61fd8672ee5406b770d80e53fa118b/research/erdos142/prime-row-rigidity/adaptive-upper.md}{mathematical write-up and replay instructions} describe the verification. A fresh audit of the two endpoint theorems listed only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

The formalized proofs use explicit arithmetic variants of the constructions presented here. A formal proof of the same endpoint is not a claim that every intermediate statement in the manuscript is checked verbatim.

\paragraph{Identification of the formal endpoint.}
The original definition \nolinkurl{Erdos142FirstHorizon.firstFailure}, in \href{https://github.com/igor9silva/open-math-agents/blob/d3c3f1575f61fd8672ee5406b770d80e53fa118b/research/erdos142/prime-row-rigidity/lean/PrimeiroHorizonteIncompativel.lean}{\nolinkurl{PrimeiroHorizonteIncompativel.lean}}, is a priori a different extremal threshold: the least horizon $h$ such that every $p$-term-AP-free subset of the natural numbers fails to attain the optimum in at least one prefix $[n]$ with $n\leq h$. The identification needed here is supplied by the theorem \nolinkurl{Erdos142MixedPlateau.plateau_anywhere}, in \href{https://github.com/igor9silva/open-math-agents/blob/d3c3f1575f61fd8672ee5406b770d80e53fa118b/research/erdos142/prime-row-rigidity/lean/LimiarDeMaranNoPlato.lean}{\nolinkurl{LimiarDeMaranNoPlato.lean}}. Its hypotheses are primality of $p$, $3\leq p$, and $\texttt{start}\,p\leq n$; its conclusion is
\[
 \texttt{firstFailure}\,p\leq n
 \quad\Longleftrightarrow\quad
 (p-1)^2<r_p(n),
\]
where \texttt{start} $p=(p-1)p=w$. The same file proves \texttt{start\_value}, identifying $r_p(w)=(p-1)^2$. Substitution of $n=w$ gives $\texttt{firstFailure}\,p>w$. For every $j\geq 1$, taking $n=w+j$ then shows that $r_p(w+j)>(p-1)^2$ if and only if $j\geq\texttt{firstFailure}\,p-w$. This positive difference is therefore the minimum defining $D(p)$. The theorem \nolinkurl{sharp_range} in the same file gives the equality criterion $s+1<D(p)$ for $w_2(p;p+s)$, since $(p-1)^2+p+s=w+s+1$.

\paragraph{Reproduction.}
The pinned \href{https://github.com/igor9silva/open-math-agents/blob/d3c3f1575f61fd8672ee5406b770d80e53fa118b/research/erdos142/prime-row-rigidity/README.md}{replay guide} and \href{https://github.com/igor9silva/open-math-agents/blob/d3c3f1575f61fd8672ee5406b770d80e53fa118b/research/erdos142/prime-row-rigidity/modules.tsv}{source manifest} identify the original verification package; the mathematical account reports compilation and replay of the constituent modules. The guide specifies Lean 4.33.1 and a prepared checkout of \href{https://github.com/google-deepmind/formal-conjectures/tree/9097e2f90e66d2f6244209cb1c07f7120d17ec53}{Formal Conjectures} at commit \nolinkurl{9097e2f90e66d2f6244209cb1c07f7120d17ec53}. Its \href{https://github.com/google-deepmind/formal-conjectures/blob/9097e2f90e66d2f6244209cb1c07f7120d17ec53/lake-manifest.json}{dependency manifest} pins Mathlib v4.33.1 at \nolinkurl{0df444a360eaa60ab8c11dca51a86af692955474}. From the directory of the pinned research package, after preparing the Formal Conjectures checkout and its dependencies, the documented command is
\begin{verbatim}
python3 verify.py /path/to/formal-conjectures
\end{verbatim}
The \href{https://github.com/igor9silva/open-math-agents/blob/d3c3f1575f61fd8672ee5406b770d80e53fa118b/research/erdos142/prime-row-rigidity/verify.py}{verifier} checks the toolchain and SHA-256 digest of every listed source (including hash-pinned community inputs), compiles each module in a fresh temporary directory with the prepared dependency path, and replays its proof object using \texttt{leanchecker -v}. A fresh local verification on 12 December 2026 matched the SHA-256 digests of all 195 sources in the manifest, including both external inputs. All 195 modules compiled and passed \texttt{leanchecker -v}. Independent modules were scheduled in parallel. On this machine the compiler memory limit of \texttt{-M 7500} was insufficient for \nolinkurl{JanelasVinteTres}, a finite check for $p=23$ outside the main theorem's import graph. Recompiling that module with \texttt{-M 14000} sufficed without changing any proof source. The analytical proof in Sections~\ref{sec:upper}--\ref{sec:lower} proceeds independently of this formal verification. No Lean source is redistributed with this paper.

\paragraph{Additional quantitative bounds from the accompanying development.}
The self-contained analytical proof gives the lower coefficient $1/1100$ without evaluating the threshold for $p$. In the external formalization record \cite{SilvaLower}, let $\lambda=\lfloor\log_2 p\rfloor+1$ and $T=\max(2^{40},66\lambda)$. For prime $p\geq2^{192}$, the record reports a plateau at every integer offset $j\geq1$ satisfying
\[
 [2(T+195\lambda)+4]j\leq p.
\]
Under the additional condition $66\lambda\geq2^{40}$ it reports $p<800D(p)\log p$. These stronger quantitative bounds belong to the companion formal development, not to the self-contained analytical proof in this manuscript, and are not needed for its main theorem. The corresponding declarations are \nolinkurl{Erdos142Continuation.effective_log_plateau} and \nolinkurl{Erdos142Continuation.natural_log_wait} in \href{https://github.com/igor9silva/open-math-agents/blob/d3c3f1575f61fd8672ee5406b770d80e53fa118b/research/erdos142/prime-row-rigidity/lean/EsperaDeOrdemPrimoSobreLog.lean}{\nolinkurl{EsperaDeOrdemPrimoSobreLog.lean}}. Here \nolinkurl{Erdos142PrimeRigidity.bits} is $\lambda$.

%% file: sections/open-problems.tex
\section{Open problems}
Theorem~\ref{thm:main} bounds the normalized quantity $D(p)\log p/p$ away from zero and infinity for sufficiently large primes. It does not imply that
\[
\lim_{\substack{p\to\infty\\p\ {\rm prime}}}\frac{D(p)\log p}{p}
\]
exists, nor does it determine its value if it exists. Further public research notes \cite{log15,log18} investigate stronger unconditional estimates for the lower and upper limiting coefficients, respectively; the later multiscale dual argument \cite{log23} concerns the restricted problem of Remark~\ref{rem:one}. These extensions are not established by the proofs in this paper. In particular, proving the order of $D_1(p)$ does not show that the unrestricted optimum can be attained, even asymptotically, by restoring a single multiple. Nor do improving upper and lower coefficients establish convergence. We leave both the existence of the unrestricted limit and its value open.